\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,graphicx,booktabs,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{pdftitle={Two primitive Gaussian Fermat--Catalan identities},pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
pdfsubject={Two checked examples for the Gaussian Fermat--Catalan problem},pdfkeywords={Gaussian integers, perfect powers, primitive solutions}}
\title[Two Gaussian Fermat--Catalan identities]{Two primitive Gaussian Fermat--Catalan identities}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation.}
\begin{document}
\begin{abstract}
We exhibit pairwise coprime Gaussian integer solutions with exponent triples $(2,3,13)$ and $(3,9,2)$. The second follows from an integer identity recorded by P.-J. Cazorla Garc\'ia. Norms distinguish both triples from the examples on Ed Pegg Jr.'s published list.
\end{abstract}
\maketitle
\section{Two identities}
Ed Pegg Jr.\ asks for additional pairwise coprime solutions of
\(X^p+Y^q=Z^r\) in the Gaussian integers with
\(1/p+1/q+1/r<1\) \cite{pegg}. Two examples are
\begin{align}
(2761+2761i)^2+(239i)^3&=(3i)^{13},\label{eq:first}\\
(2797i)^3+(13i)^9&=(75090-75090i)^2.\label{eq:second}
\end{align}
In both examples every base is a nonunit. The sums of the reciprocal
exponents are \(71/78\) and \(17/18\), respectively.

\section{Verification}
It suffices to check the integer identities
\[
239^3+3^{13}=15\,246\,242=2\cdot2761^2,\qquad
2797^3-13^9=11\,277\,016\,200=2\cdot75090^2.
\]
Indeed, \((1+i)^2=2i\), \((1-i)^2=-2i\),
\(i^3=-i\), and \(i^9=i^{13}=i\). Multiplying the first integer identity
by \(i\) and the second by \(-i\) gives \eqref{eq:first}
and \eqref{eq:second} after rearrangement.

For \(z=a+bi\), let \(N(z)=a^2+b^2\). The norms of the three bases,
in their displayed order, are
\[
(15\,246\,242,\ 57\,121,\ 9),\qquad
(7\,823\,209,\ 169,\ 11\,277\,016\,200).
\]
Within each triple the three pairwise greatest common divisors are all
\(1\). A common nonunit Gaussian divisor would have an integer norm
greater than \(1\) dividing the corresponding two norms. Thus the three
bases of each identity are pairwise coprime.

\section{Origin of the examples}
The search tested whether the sum or difference of two odd powers was
twice a square, as suggested by Fred W. Helenius's example with bases
\(5i,3i,34-34i\) on Pegg's list \cite{pegg}.
The integer relation underlying \eqref{eq:second} already appears in
Pedro-Jos\'e Cazorla Garc\'ia's work on differences of powers
\cite{cazorla}. The two displayed Gaussian triples have different lists
of base norms from the examples on Pegg's page. Unit associates,
conjugation, and permutation preserve the unordered norm list.

OpenAI Codex carried out the search, checked the arithmetic, and prepared this note.

\end{document}